\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Af}{\mathbb A_f}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\OO}{\mathcal O}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\title{Integral Charge Descent for Rank-Two Attractors:\\
the Charge Discriminant is a Galois Invariant}
\author{Christopher D. Long}
\date{19 December 2026; revised 20 December 2026}
\hypersetup{pdftitle={Integral Charge Descent for Rank-Two Attractors: the Charge Discriminant is a Galois Invariant},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Which integral data of a rank-two Calabi--Yau attractor survive Galois conjugation of a model? Let $\Gamma(X)$ be the lattice of integral charges in $H^{3,0}\oplus H^{0,3}$ and $d(X)$ its covolume under the cup product. If the projector onto the charge plane is an absolute Hodge class, then every conjugate $X^\sigma$ is again rank two and $d(X^\sigma)=d(X)$. The pair $(H^3(X,\Z)_\tf,\Gamma(X))$ is determined up to integral symplectic isometry by $b_3$ and $d$, so the whole integral charge lattice and its embedding survive. The hypothesis holds unconditionally for products of singular K3 surfaces with CM elliptic curves and for their free quotients. What can change is archimedean. At a CM point the entropies of the charges are $\pi d/\sqrt{|D_\OO|}$ times the values of the norm form of an ideal class, and only that class moves. This reconciles the invariance of $d$ with the rise of the least per-charge discriminant from $20$ to $80$ found in our earlier work. For rank-two counting, conjugates keep their discriminant exactly. Under the absolute Hodge conjecture, on families whose monodromy has level at least three, Galois orbits of rank-two points have size $O_\varepsilon(d^\varepsilon)$, and finiteness is equivalent to a polynomial lower bound for these orbits.
\end{abstract}

\section{The question and the answer}\label{sec:intro}
Let $X$ be a smooth projective complex threefold with $h^{3,0}=1$. Write $H=H^3(X,\Z)_\tf$ for integral cohomology modulo torsion, with the unimodular alternating cup-product form $Q$. Following Moore~\cite{Moore} and~\cite{RT2,LongII} put
\[
 P=P(X)=\big(H^{3,0}\oplus H^{0,3}\big)\cap H_\Q,\qquad
 \Gamma=\Gamma(X)=H\cap\big(H^{3,0}\oplus H^{0,3}\big).
\]
We call $X$ \emph{rank two} if $\rank\Gamma=2$, equivalently $P_\C=H^{3,0}\oplus H^{0,3}$. Such points were found in a one-parameter family by Candelas, de la Ossa, Elmi and van Straten~\cite{CdOEvS}. Then $Q|_P$ is nondegenerate, and the \emph{charge discriminant} is $d(X)=|Q(e,f)|$ for a basis $e,f$ of $\Gamma$. Our paper~\cite{RT2} counts rank-two points by $d$. Our paper~\cite{LongII} studies Moore's per-charge discriminant on $S\times E$~\cite[\S13]{Moore}, in the setting of Benjamin, Kachru, Ono and Rolen~\cite{BKOR}. Its least value is \emph{not} preserved by conjugation. We ask which integral attractor data do survive.

For $\sigma\in\operatorname{Aut}(\C)$ let $X^\sigma=X\times_{\C,\sigma}\C$. Its topology can differ from that of $X$~\cite{Serre}. Let $\pi_P\in\End(H_\Q)$ be the $Q$-orthogonal projector onto $P$. It is a Hodge class in $\End H^3(X)\subset H^6(X\times X,\Q)(3)$. We say $\pi_P$ is \emph{absolute Hodge} in the sense of Deligne~\cite[I, \S2]{DMOS}: for every $\sigma$, its de Rham and finite-adelic \'etale components transport to the realizations of a rational Hodge class on $X^\sigma\times X^\sigma$. Algebraic classes are absolute Hodge, and so are all Hodge classes on abelian varieties~\cite[I, Theorem~2.11]{DMOS}. The Hodge conjecture predicts that every Hodge class is absolute Hodge.

\begin{theorem}[The discriminant descends]\label{th:main}
Let $X$ be rank two and suppose $\pi_P$ is absolute Hodge. Then for every $\sigma\in\operatorname{Aut}(\C)$:
\begin{enumerate}
\item $X^\sigma$ is rank two;
\item for every prime $\ell$, \'etale transport $\tau_\sigma\colon H\otimes\Z_\ell\to H^3(X^\sigma,\Z)_\tf\otimes\Z_\ell$ carries $\Gamma(X)\otimes\Z_\ell$ onto $\Gamma(X^\sigma)\otimes\Z_\ell$ and multiplies $Q$ by a unit of $\Z_\ell$;
\item $d(X^\sigma)=d(X)$.
\end{enumerate}
\end{theorem}

The integral data carry nothing beyond $d$:

\begin{lemma}[Primitive rank-two sublattices]\label{lem:orbit}
Let $H$ be a unimodular alternating lattice of rank $2n\ge4$ and $\Gamma\subset H$ a primitive rank-two sublattice with $Q|_\Gamma$ nondegenerate, $d=|Q(e,f)|$. Then there is a symplectic basis $e_1,f_1,\dots,e_n,f_n$ of $H$ with $\Gamma=\Z e_1+\Z(df_1+e_2)$. Hence the $\Sp(H)$-orbit of $\Gamma$ is determined by $d$.
\end{lemma}

\begin{corollary}[The integral charge lattice survives]\label{cor:pair}
Under the hypotheses of Theorem~\ref{th:main} there is an integral symplectic isometry $H^3(X,\Z)_\tf\to H^3(X^\sigma,\Z)_\tf$ carrying $\Gamma(X)$ onto $\Gamma(X^\sigma)$.
\end{corollary}

\begin{proof}
\'Etale comparison gives $b_3(X^\sigma)=b_3(X)$. If $b_3=2$ then $\Gamma=H$ and $d=1$ on both sides. Otherwise apply Lemma~\ref{lem:orbit} on both sides with the common value of $d$ from Theorem~\ref{th:main}.
\end{proof}

So everything integral survives. The isometry of Corollary~\ref{cor:pair} is abstract, but Theorem~\ref{th:main}(2) gives a canonical adelic one. The closest precedent is Shimada's theorem that the transcendental lattices of the conjugates of a singular K3 surface lie in a single genus~\cite[Theorem~2(T)]{Shimada}. There the lattice is the orthogonal complement of the conjugation-invariant N\'eron--Severi lattice, and discriminant forms suffice. Here the plane is cut out by a Hodge class, which is why we transport it with an absolute Hodge projector.

What does not survive is the Hodge metric on $\Gamma$, equivalently the entropies $S(\gamma)=\pi|Z(\gamma)|^2=\tfrac\pi2Q(C\gamma,\gamma)$ of individual charges, normalized as in~\cite{RT2}. At CM points it has a clean description.

\begin{proposition}[What moves]\label{pr:spectrum}
Let $X$ be rank two with $\End_{\rm Hdg}(P)=K$ imaginary quadratic. Let $\OO$ be the order of $K$ preserving $\Gamma$, and $\mathfrak a\subset K$ a lattice with multiplier order $\OO$ corresponding to $\Gamma$ (defined in \S\ref{sec:spectrum}). Then
\[
 \{S(\gamma):0\ne\gamma\in\Gamma\}
 =\frac{\pi d}{\sqrt{|D_\OO|}}\Big\{\frac{N(\lambda)}{N(\mathfrak a)}:0\ne\lambda\in\mathfrak a\Big\}.
\]
The right side is $\pi d/\sqrt{|D_\OO|}$ times the set of values of the primitive positive binary form of discriminant $D_\OO$ attached to the class of $\mathfrak a$ in $\Pic(\OO)$. If the Hodge endomorphisms of $P$ are also absolute Hodge, then $X^\sigma$ has CM by the same order $\OO$, and only the class $[\mathfrak a]\in\Pic(\OO)$ up to inversion can change.
\end{proposition}

In the product case our paper~\cite{LongII} computes how the class changes: by the cube of the elliptic class~\cite[Theorem~4.1]{LongII}. Proposition~\ref{pr:spectrum} turns Moore's discriminant into this language. For products $|\Delta(\gamma)|=(S(\gamma)/\pi)^2$, so the least $|\Delta|$ is $d^2a^2/|D_\OO|$, with $a$ the minimum of the class. In the table of~\cite[\S1]{LongII}, $d=|D|$ in every column, while $a$ runs through $1,2,1$ at $-23$ and $1,2,3$ at $-47$.

\begin{example}
Let $S$ be a singular K3 surface and $E$ an elliptic curve with CM by the maximal order of $K=\Q(\sqrt D)$, where $D=-\det T_S$ is fundamental. Then $S\times E$ is rank two~\cite[Proposition~2.3]{LongII}, and $\pi_P$ is algebraic, so Theorem~\ref{th:main} and Proposition~\ref{pr:spectrum} hold unconditionally; see \S\ref{sec:example}. With $T_S$ of Gram $m\left(\begin{smallmatrix}2a&b\\ b&2c\end{smallmatrix}\right)$ one finds $d=m|D|$ for every pair of form classes on $S$ and $E$. The script \texttt{anc/check\_charge\_descent.py} verifies this exactly on 1,176 lattices. It also reproduces all three rows of the table in~\cite[\S1]{LongII} and checks Proposition~\ref{pr:spectrum} on every charge in a box.
\end{example}

\begin{corollary}[Consequences for rank-two counting]\label{cor:count}
Let $\mathcal X\to S$ be a smooth projective family of Calabi--Yau threefolds over a number field $k$. Suppose $V=R^3\pi_*\Z_\tf$ satisfies \textup{(L3)} and $\mathcal R\ne S$, and let $E$ be the union of positive-dimensional strict special subvarieties, in the notation of~\cite{RT2}. Assume that every Hodge class on every power of every fiber is absolute Hodge. Then:
\begin{enumerate}
\item $\mathcal R\setminus E\subset S(\overline{\Q})$, the group $\operatorname{Gal}(\overline\Q/k)$ preserves $\mathcal R\setminus E$, and $d(\sigma z)=d(z)$;
\item $[k(z):k]\le\#\{s\in\mathcal R\setminus E:d(s)=d(z)\}\ll_{V,\varepsilon}d(z)^\varepsilon$ for $z\in\mathcal R\setminus E$;
\item $\mathcal R\setminus E$ is finite if and only if there is $\delta>0$ with $[k(z):k]\ge d(z)^\delta$ for all but finitely many $z\in\mathcal R\setminus E$.
\end{enumerate}
\end{corollary}

After~\cite[Corollary~9]{RT2} we listed three open inputs for finiteness: algebraicity of rank-two points, Galois stability of rank two with polynomial control of the discriminant, and a lower bound for orbits. Our paper~\cite{LongI} proves the first two under comparison hypotheses. Theorem~\ref{th:main} gives the discriminant control with exponent one wherever rank two is transported as above. Under the absolute Hodge conjecture the first two inputs hold, and only the orbit lower bound remains. By part~(2) of Corollary~\ref{cor:count} that lower bound is equivalent to finiteness.

\section{Proof of Theorem~\ref{th:main}}
Write $H'=H^3(X^\sigma,\Z)_\tf$ and $Q'$ for its form. The scheme isomorphism $X^\sigma\to X$ over $\operatorname{Spec}\sigma$ induces isomorphisms of $\ell$-adic cohomology. Compose with Artin's comparison $H^3(X,\Z)\otimes\Z_\ell\cong H^3_\et(X,\Z_\ell)$~\cite[Theorem~21.1 and \S1]{Milne} on both sides and pass to quotients by torsion. This gives a $\Z_\ell$-linear isomorphism
\[
 \tau_\sigma\colon H\otimes\Z_\ell\to H'\otimes\Z_\ell .
\]
Comparison and transport are compatible with cup products. On $H^6$ both sides are free of rank one, and $\tau_\sigma$ is an isomorphism between them. With the Betti orientations this is multiplication by some $u_\ell\in\Z_\ell^\times$. Hence
\begin{equation}\label{eq:unit}
 Q'(\tau_\sigma x,\tau_\sigma y)=u_\ell\,Q(x,y)\qquad(x,y\in H\otimes\Z_\ell).
\end{equation}
The exact value of $u_\ell$, a power of the cyclotomic character up to sign, is not needed.

\emph{Rank two.} Under K\"unneth and Poincar\'e duality, which are compatible with the comparison isomorphisms, transport of the class of an endomorphism is conjugation by the transport maps~\cite[Example~15]{CS}. Since $\pi_P$ is absolute Hodge, there is a rational Hodge endomorphism $\pi'$ of $H'_\Q$ with the following realizations. Its $\ell$-adic realization is $\tau_\sigma\pi_P\tau_\sigma^{-1}$ for all $\ell$. Its de Rham realization is $\sigma_\dR\pi_P\sigma_\dR^{-1}$, where $\sigma_\dR\colon H^3_\dR(X)\otimes_{\C,\sigma}\C\to H^3_\dR(X^\sigma)$ is base change of algebraic de Rham cohomology. The relations $\pi_P^2=\pi_P$ and $\rank\pi_P=2$ transport, and $H'_\Q\to H'\otimes\Q_\ell$ is injective. So $\pi'$ is an idempotent of rank two, and $P'=\operatorname{im}\pi'$ is a rational sub-Hodge structure of dimension two. Base change of algebraic de Rham cohomology preserves the Hodge filtration~\cite[\S2.2]{CS}, so $\sigma_\dR F^3H^3_\dR(X)=F^3H^3_\dR(X^\sigma)=H^{3,0}(X^\sigma)$. Since $\pi_P$ is the identity on $H^{3,0}(X)\subset P_\C$, $\pi'$ is the identity on $H^{3,0}(X^\sigma)$, and $H^{3,0}(X^\sigma)\subset P'_\C$. As $P'$ is rational, $P'_\C$ is stable under complex conjugation and contains $H^{0,3}(X^\sigma)$. By dimension $P'_\C=H^{3,0}(X^\sigma)\oplus H^{0,3}(X^\sigma)$, so $X^\sigma$ is rank two with plane $P'$.

\emph{The lattices.} Because $\Gamma$ is saturated in $H$, the quotient $H/\Gamma$ is torsion free. Hence $\Gamma\otimes\Z_\ell=(P\otimes\Q_\ell)\cap(H\otimes\Z_\ell)$. The same holds for $\Gamma'=\Gamma(X^\sigma)$. Since $\pi'\otimes\Q_\ell=\tau_\sigma\pi_P\tau_\sigma^{-1}$, we have $\tau_\sigma(P\otimes\Q_\ell)=P'\otimes\Q_\ell$. Also $\tau_\sigma(H\otimes\Z_\ell)=H'\otimes\Z_\ell$, so $\tau_\sigma(\Gamma\otimes\Z_\ell)=\Gamma'\otimes\Z_\ell$. Together with~\eqref{eq:unit} this proves~(2).

\emph{The discriminant.} For a basis $e,f$ of $\Gamma$ the ideal of $\Z_\ell$ generated by $Q(\Gamma\otimes\Z_\ell,\Gamma\otimes\Z_\ell)$ is $d\Z_\ell$, since $Q(e,e)=Q(f,f)=0$. By~(2) and~\eqref{eq:unit} the corresponding ideal for $\Gamma'$ is $u_\ell d\Z_\ell=d\Z_\ell$. It is also $d'\Z_\ell$ with $d'=d(X^\sigma)$. Thus $v_\ell(d')=v_\ell(d)$ for every $\ell$, and $d'=d$ since both are positive integers.\qed

\begin{remark}
Only the integral \'etale lattice and the transported plane enter. No comparison of Hodge metrics is used, and none would be true: the metric is where conjugates differ (Proposition~\ref{pr:spectrum}). Without the absolute Hodge hypothesis the argument still shows the following. If $\tau_\sigma(P\otimes\Af)$ is the adelic completion of the extreme plane of $X^\sigma$, then the discriminants agree.
\end{remark}

\section{Proof of Lemma~\ref{lem:orbit}}
Let $e,f$ be a basis of $\Gamma$ with $Q(e,f)=d>0$. Since $\Gamma$ is primitive, $e$ is primitive in $H$. By unimodularity there is $f_1$ with $Q(e,f_1)=1$, and $\langle e,f_1\rangle^\perp$ is unimodular, so $e$ is the first vector of a symplectic basis. Put $e_1=e$ and $H_1=\langle e_1,f_1\rangle^\perp$, unimodular of rank $2n-2\ge2$. Then
\[
 f=ae_1+df_1+ch_0,\qquad h_0\in H_1\ \text{primitive},\ c\ge0 .
\]
An element $xe_1+y(df_1+ch_0)$ is divisible by $k$ only if $k\mid x$, $k\mid yd$ and $k\mid yc$. So primitivity of $\Gamma$ is equivalent to $\gcd(c,d)=1$. If $c=0$ this forces $d=1$. The same argument shows that $\Sp(H_1)$, which fixes $e_1$ and $f_1$, is transitive on primitive vectors of $H_1$, so we may take $h_0=e_2$. For $u\in H_1$ and $\lambda\in\Z$ define
\[
 \varphi_u(e_1)=e_1,\quad \varphi_u(f_1)=f_1+u+\lambda e_1,\quad \varphi_u(h)=h+Q(u,h)e_1\ (h\in H_1).
\]
A direct check gives $Q(\varphi_uf_1,\varphi_uh)=Q(u,h)\bigl(1+Q(f_1,e_1)\bigr)=0$, and the other pairings are unchanged. So $\varphi_u$ preserves $Q$ and lies in $\Sp(H)$. Taking $u=f_2$,
\[
 \varphi_u(f)=a'e_1+df_1+(ce_2+df_2),
\]
and $ce_2+df_2$ is primitive in $H_1$ because $\gcd(c,d)=1$. Moving it to $e_2$ by $\Sp(H_1)$ and replacing $f$ by $f-a'e_1$ gives $\Gamma=\Z e_1+\Z(df_1+e_2)$. This lattice is primitive with discriminant $d$.\qed

\section{Proof of Proposition~\ref{pr:spectrum}}\label{sec:spectrum}
Since $K$ acts on $P$ by Hodge endomorphisms, $P$ is a one-dimensional $K$-vector space, and $H^{3,0}$ is the eigenline for one embedding $K\subset\C$. Choose a generator $\Omega\in P\otimes_\Q K$ of this eigenline and write $\bar\Omega$ for its conjugate under $\operatorname{Gal}(K/\Q)$. Then $\lambda\mapsto\gamma_\lambda=\lambda\Omega+\bar\lambda\bar\Omega$ is a $\Q$-linear isomorphism $K\to P$, and $\alpha\gamma_\lambda=\gamma_{\alpha\lambda}$ for $\alpha\in K$. Put $\mathfrak a=\{\lambda:\gamma_\lambda\in\Gamma\}$. Its multiplier order is $\OO$, and rescaling $\Omega$ by $K^\times$ changes $\mathfrak a$ by a principal factor. Swapping the roles of $\Omega$ and $\bar\Omega$ inverts the class.

Let $c_0=|Q(\Omega,\bar\Omega)|$. With the sign fixed by $Q(Cx,x)>0$,
\[
 Q(\gamma_\lambda,\gamma_\mu)=\pm c_0\cdot 2\operatorname{Im}(\lambda\bar\mu),\qquad
 Q(C\gamma_\lambda,\gamma_\lambda)=2c_0|\lambda|^2 .
\]
For a basis of $\mathfrak a$, $|\operatorname{Im}(\lambda\bar\mu)|$ is the covolume $N(\mathfrak a)\sqrt{|D_\OO|}/2$, where $N(\mathfrak a)$ is the covolume of $\mathfrak a$ relative to $\OO$. Hence $d=c_0N(\mathfrak a)\sqrt{|D_\OO|}$ and
\[
 S(\gamma_\lambda)=\tfrac\pi2Q(C\gamma_\lambda,\gamma_\lambda)=\frac{\pi d}{\sqrt{|D_\OO|}}\cdot\frac{N(\lambda)}{N(\mathfrak a)} .
\]
A lattice in $K$ is invertible over its multiplier order, and $N(\lambda)/N(\mathfrak a)$ is then the primitive positive form of discriminant $D_\OO$ attached to $[\mathfrak a]$~\cite[Theorem~7.7]{Cox}; compare~\cite[Appendix~A]{Moore}. Its values do not change under inversion of the class.

For the last assertion, transport the $K$-action as in the proof of Theorem~\ref{th:main}. Extend each Hodge endomorphism of $P$ by zero on the sub-Hodge structure $P^\perp$. The transported action is a rational Hodge action on $P'$, so $X^\sigma$ has CM by $K$. The order of $\Gamma'$ is $\{x\in K:x\Gamma'\subset\Gamma'\}$. By Theorem~\ref{th:main}(2) its completion at every $\ell$ equals that of $\OO$. An order is determined by its completions, so it is $\OO$. Thus $d$ and $D_\OO$ agree on both sides. By the formula, the entropy spectra differ only through $[\mathfrak a]$. If $\sigma$ acts on $K$ by complex conjugation, $H^{3,0}(X^\sigma)$ is the eigenline for the other embedding, which accounts for the inversion.\qed

\section{The product example}\label{sec:example}
Let $S$ and $E$ be as in the Example. We show that $\pi_P$ is algebraic. The K\"unneth projector onto $H^2(S)\otimes H^1(E)$ is algebraic, and so is the projector onto $T_S\otimes\Q$, the complement of the span of divisor classes. By Shioda and Inose~\cite{SI}, as presented integrally by Shimada~\cite[\S\S5--6]{Shimada}, $T_S\otimes\Q$ is identified with the transcendental space of an abelian surface $F_1\times F_2$ with CM by $K$, through an algebraic correspondence. That space lies in $H^1(F_1)\otimes H^1(F_2)$. Endomorphisms of $F_1$ act on it through the first factor, so $K$ acts on $T_S\otimes\Q$ by algebraic correspondences. Normalize this action and the action of $K=\End(E)\otimes\Q$ on $H^1(E)$ so that $\alpha\in K$ acts on $H^{2,0}(S)$ and on $H^{1,0}(E)$ through the same embedding $\varphi$. Fix $\alpha\in K\setminus\Q$ and put $A=\alpha\otimes1-1\otimes\alpha$ on $T_S\otimes H^1(E)$. Its eigenvalues are $0$ on $H^{2,0}\otimes H^{1,0}$ and $H^{0,2}\otimes H^{0,1}$, and $\pm(\varphi(\alpha)-\bar\varphi(\alpha))\ne0$ on the mixed summands. So $P=\ker A$. Since $(\varphi(\alpha)-\bar\varphi(\alpha))^2\in\Q$, the projector onto $\ker A$ along the other eigenspaces is a polynomial in $A$ with rational coefficients. It is therefore algebraic. On the free quotient $Y=(S\times E)/G$ of~\cite[\S7]{LongII}, the plane is $G$-invariant. The projector $\tfrac1{|G|}p_*\circ\pi_P\circ p^*$ for the quotient map $p$ is again algebraic.\qed

\section{Proof of Corollary~\ref{cor:count}}
Let $z\in\mathcal R\setminus E$ and $w_z=e\wedge f\in\bigwedge^2V_z$. By~\cite[\S6, ``Other counts'']{RT2}, $z$ is an isolated point of the Hodge locus of $w_z$. So the component of the locus of Hodge classes through $w_z$ lies over the single point $z$. Since $w_z$ is absolute Hodge, Voisin's theorem~\cite{Voisin}, in the form of~\cite[Theorem~47]{CS}, shows that this component is defined over $\overline\Q$. Hence $z\in S(\overline\Q)$. A special subvariety $Y$ is a component of the locus where a Hodge tensor $t$ on a power of the fibers stays Hodge. By the same theorem $\sigma(Y)$ lies in the locus where $\sigma(t)$ is Hodge, hence in a special subvariety of dimension at least $\dim Y$. That special subvariety is strict, since otherwise $\sigma(t)$ would be Hodge everywhere and so, applying $\sigma^{-1}$, would $t$. Thus $\sigma(E)\subset E$ for every $\sigma$, and $E$ is Galois stable. Theorem~\ref{th:main} applies at $z$, since $\pi_{P_z}$ is a Hodge class on $X_z\times X_z$. Using $X_{\sigma z}=X_z^\sigma$ for $\sigma\in\operatorname{Gal}(\overline\Q/k)$, it gives $\sigma z\in\mathcal R$ and $d(\sigma z)=d(z)$. This proves~(1).

The $[k(z):k]$ conjugates of $z$ are distinct points of $\mathcal R\setminus E$ with discriminant $d(z)$. Theorem~2 of~\cite{RT2} bounds the number of such points by $O_\varepsilon(d(z)^\varepsilon)$, giving~(2). In~(3), the forward direction is~\cite[Corollary~9]{RT2} with $A=1$, legitimate by~(1). The converse is vacuous for a finite set.\qed

\section{Remarks}
\paragraph{The cube in general.} In the product case the class $[\mathfrak a]$ changes by $c^3$, where $c$ is the class by which $\sigma$ moves elliptic period lattices~\cite[Theorem~4.1]{LongII}. For an arbitrary CM rank-two point, $P$ is a weight-three CM Hodge structure of type $(3,0)+(0,3)$, and its reflex norm is the cube of the elliptic one. An earlier version of this remark suggested that the hypotheses of Proposition~\ref{pr:spectrum} suffice for the same cube law. They do not suffice for the argument: Deligne's main theorem of complex multiplication~\cite{DMOS} applies to CM motives of abelian type, and membership of $P$ in that category is an extra absolute Hodge condition. In a companion note (\href{https://github.com/long-mathematics/swampland-conjectures/blob/main/CUBE-LAW.md}{\texttt{CUBE-LAW.md}} in the project repository) we prove the cube law, $[\Gamma(X^\sigma)]=c(\sigma)^{-3}[\Gamma(X)]$ for $\sigma$ fixing $K$, under the additional hypothesis that the Hodge isomorphism between $P$ and the $(3,0)+(0,3)$ piece of $H^3(F^3)$, for a CM elliptic curve $F$, is absolute Hodge. This holds under the Hodge conjecture and in the product and quotient examples.

\paragraph{Shortest charges.} Proposition~\ref{pr:spectrum} makes the obstruction in~\cite[\S6]{RT2} explicit at CM points. The shortest charge has entropy $S_{\min}=\pi d\,a/\sqrt{|D_\OO|}$, where $a\le\sqrt{|D_\OO|/3}$ is the minimum of the class. A long thin lattice means large $|D_\OO|$ with small $a$. Since $d\le S_{\min}\sqrt{|D_\OO|}/\pi$, a polynomial bound for $|D_\OO|$ in terms of $S_{\min}$ at CM rank-two points would let the count by discriminant control the count by shortest charge there. Such a bound is a height statement of Andr\'e--Oort type, which the Hodge-class method of~\cite{RT2} does not reach. Under the hypotheses of Corollary~\ref{cor:count}, strengthened to absolute Hodge classes on products of powers of fibres with abelian varieties, the cube law gives Galois orbits of size at least $|\Pic(\OO)^3|$ at fixed $d$. With~\cite[Theorem~2]{RT2}, Siegel's theorem and the Ellenberg--Venkatesh bound for $3$-torsion this yields $|D_\OO|\ll_\varepsilon d^\varepsilon$ and $d\ll_\varepsilon S_{\min}^{1+\varepsilon}$ at CM points outside $E$; see the companion note. At non-CM rank-two points the Hodge metric has no such arithmetic description.

\paragraph{Scope.} Charges are integral Betti classes modulo torsion, as in~\cite{RT2,LongII}. Theorem~\ref{th:main}, Lemma~\ref{lem:orbit} and Proposition~\ref{pr:spectrum} need no hypothesis beyond the absolute Hodge properties stated. Those properties are known in the product and quotient examples, and open for the hypergeometric one-parameter families. We make no claim about microscopic states or the stability of the charges.

\begingroup\small\raggedright

\endgroup
\end{document}